\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={One light cone in four places: an expanding leaf, crossing shells, Buchdahl's bound and the translations of null infinity},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{One light cone in four places: an expanding leaf, crossing
shells, Buchdahl's bound and the translations of null infinity}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
In kinematic selection the universe is one round three-sphere, the leaf,
advancing through flat Euclidean four-space. No measurement made on one
position of the leaf can say where the next one sits. This freedom of
placement is five numbers: a growth \(A\) and a shift \(b\) of the
centre, combined in the advance \(N = A - b\cdot x\) of each point.

These five numbers form a Minkowski space, although nothing in
four-space is Lorentzian. We show that its light cone does the work in
four places usually treated apart. A leaf advances outward at every
point, as the forced advance requires, exactly when \((A, b)\) is future
timelike, and then it never crosses its own past. Szekeres shells do not
cross on the same condition. A uniform star exists exactly when its pair
is timelike, and Buchdahl's bound is the light cone itself. At null
infinity the pair is a translation, and its length is the spacetime
interval. In every case the squared length is a curvature: that of the
sphere rescaled by its own advance.

In a star the two parts have a meaning. Growth is the inertial density
\(\rho + p\) and shift is the gravitating density \(\rho + 3p\). The
star's speed in this space is \(\beta = (1 + 3w)/3(1 + w)\) at its
centre, where \(w = p/\rho\): \(\tfrac13\) for dust, \(\tfrac12\) for
radiation, \(\tfrac23\) for the stiffest causal matter, \(1\) at
Buchdahl's bound. A universe filled with the same matter expands as
\(t^{1-\beta}\) while its curvature is negligible.

On a smooth round leaf, four separate principles pick the same history:
the centre at rest. Mass tilts the leaf and forces matter to slip along
it, and for dust around one mass, the case computed, no placement
removes all the slip: with lumps the leaf is the matter's rest frame as
nearly as they allow.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25716965}{10.5281/zenodo.25716965},
with its verification scripts (tests 177, 302, 318, 632, 756, 3026 and
3080, and \texttt{p14\_checks.py}) and a run log. Appendix V indexes
every displayed result against the check that verifies it and discloses
the use of AI systems. The author's other work is archived at concept
DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

Kinematic selection (KS) has one postulate: matter lies on its own
proper-time level sets in a flat, timeless Euclidean four-space \(E^4\)
{[}W4{]}. The present level set is the \emph{leaf}. For a homogeneous
universe it is a round \(S^3\), and its history is the closed Friedmann
universe {[}W5{]}.

Slide the whole leaf by a constant vector. Its metric and its second
fundamental form do not change, so nothing measured on the leaf can
detect the move. Where the next position sits relative to this one is
therefore a separate question. We call it the \emph{placement}.

\textbf{What is known.}

\begin{itemize}
\tightlist
\item
  The conformal factors that keep a round sphere round form a Minkowski
  space, whose length is a curvature. In general this is the theory of
  Einstein scales (Bailey, Eastwood and Gover 1994). For the two-sphere
  at null infinity it goes back to Geroch (1977), and Frauendiener
  (2026) gives a clear account.
\item
  Round spheres in \(E^4\) form a de Sitter space, and nesting is its
  causal order (Hertrich-Jeromin 2003; de Boer et al.~2016).
\item
  Hellaby and Krasiński (2002) gave the condition for Szekeres shells
  not to cross. That it is a timelike condition is {[}R1{]}.
\item
  The light geometry of a uniform star is a round sphere (Abramowicz et
  al.~1997), and Buchdahl's (1959) bound is the sign of its curvature
  {[}R2{]}.
\end{itemize}

\textbf{What is new.}

\begin{itemize}
\tightlist
\item
  The four are one statement, with one light cone and one length (Lemma
  1; Theorems 1 to 3).
\item
  A round leaf's advance and a uniform star's clock are the same
  function. The star is a velocity in the space of leaves, and
  Buchdahl's bound is the speed of light there (Theorem 2).
\item
  Growth is \(\rho + p\) and shift is \(\rho + 3p\), at every point of
  the star. This gives the ladder \(\tfrac13, \tfrac12, \tfrac23, 1\),
  and ties a star to the universe filled with the same matter (Corollary
  1, Remark 1).
\item
  The leaf's placements restrict to the translations of null infinity on
  every shell, and the leaf's changes of shape restrict to gravitational
  memory (Theorem 3).
\item
  An empty leaf has a whole hyperbolic space of possible rest frames.
  Matter picks one, and on a smooth leaf four separate principles pick
  the same one (Section 7).
\end{itemize}

This Minkowski space is a space of functions on a sphere. It is not
spacetime, and the reconstruction {[}W4{]} is not used to get it.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-five-numbers-and-their-light-cone}{%
\subsection{2. The five numbers and their light
cone}\label{the-five-numbers-and-their-light-cone}}

Let \(S^n\) be the unit sphere, \(x\) its position vector and \(g_0\)
its metric, with \(n \ge 2\). Write \(\mathring L u\) for the trace-free
part of \(\nabla\nabla u\).

\textbf{Lemma 1.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(\mathring Lu = 0\) exactly when \(u = A - b\cdot x\) for a
  number \(A\) and a vector \(b\).}
\item
  \emph{For such \(u\), the metric \(g_0/u^2\) has constant curvature}
  \[K = A^2 - \lvert b\rvert^2. \tag{1}\]
\item
  \emph{\(u > 0\) everywhere exactly when \(A > \lvert b\rvert\).}
\item
  \emph{A conformal map of the sphere acts on these \(u\) as a Lorentz
  transformation of \((A, b)\).}
\end{enumerate}

\emph{Proof.} If \(\nabla\nabla u = \varphi g_0\), take a divergence.
Since \(\nabla^i\nabla_i\nabla_ju = \nabla_j\Delta u + (n-1)\nabla_ju\)
and \(\Delta u = n\varphi\), this gives \(\nabla\varphi = -\nabla u\).
So \(\nabla\nabla u = -(u - A)g_0\) for a constant \(A\), and along
every geodesic \(u - A\) solves \(y'' = -y\): it is a linear function of
\(x\). The converse is direct. For (1), a metric \(u^{-2}g_0\) with
\(\nabla\nabla u = \varphi g_0\) has curvature
\(u^2 + 2u\varphi - \lvert\nabla u\rvert^2\). Here \(\varphi = A - u\)
and \(\lvert\nabla u\rvert^2 = \lvert b\rvert^2 - (A - u)^2\), which
leaves \(A^2 - \lvert b\rvert^2\). The least value of \(u\) is
\(A - \lvert b\rvert\). For the last part, if
\(\phi^*g_0 = \Omega^2g_0\) then \(u \mapsto \Omega^{-1}u\circ\phi\)
carries \(g_0/u^2\) to its pull-back, so it preserves the space of such
\(u\) and the curvature, which is the quadratic form. \(\square\)

So the functions \(u\) form a Minkowski space \(\mathbb R^{1,n+1}\) with
(1) as its length. Its signature comes from the sphere's own curvature.
There are three cases:

\begin{itemize}
\tightlist
\item
  \textbf{timelike} (and future): \(u\) is positive everywhere, and the
  rescaled sphere \(g_0/u^2\) is again round;
\item
  \textbf{null}: \(u\) vanishes at one point, and the rescaled sphere is
  flat space;
\item
  \textbf{spacelike}: \(u\) changes sign, and each side is hyperbolic
  space.
\end{itemize}

\textbf{How far a function is from the five.} For a harmonic \(f\) of
degree \(k\) on \(S^n\), with \(\Delta f = -\lambda f\) and
\(\lambda = k(k + n - 1)\),
\[\frac{\lVert\mathring Lf\rVert^2}{\lVert f\rVert^2} = \frac{n-1}n\,\lambda(\lambda - n). \tag{2}\]
This is Bochner's formula. It vanishes only at \(k = 0\) and \(1\). On
\(S^2\) it is \(\tfrac12\ell(\ell+1)(\ell-1)(\ell+2)\), the operator of
gravitational memory. On \(S^3\), with \(m = k + 1\), it is
\(\tfrac23(m^2 - 1)(m^2 - 4)\), Obata's (1962) operator on the leaf. The
two are one formula.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-leafs-own-history}{%
\subsection{3. The leaf's own history}\label{the-leafs-own-history}}

Let the leaf have radius \(R(\tau)\) and centre \(c(\tau)\). The point
\(c + Rx\) moves along the leaf's normal at the rate
\[N = \dot R + \dot c\cdot x, \tag{3}\] so the placement is the pair
\(A = \dot R\), \(b = -\dot c\). The part of the motion along the leaf
is the slip \(\dot c - (\dot c\cdot x)x\).

\textbf{Theorem 1.} \emph{A round leaf with centre \(c\) and radius
\(R\) is a unit vector \(S\) of \(\mathbb R^{5,1}\), and the space of
round leaves is the de Sitter space \(dS_5\) with}
\[\langle dS, dS\rangle = \frac{\lvert dc\rvert^2 - dR^2}{R^2}.\]
\emph{Along a history,}
\[-\langle\dot S, \dot S\rangle = \frac{\dot R^2 - \lvert\dot c\rvert^2}{R^2} = \text{the curvature of the leaf measured by its own advance, } h/N^2. \tag{4}\]
\emph{With the future the direction of growing \(R\), the following are
equivalent: the leaf advances outwards at every point, \(N > 0\); the
curve in \(dS_5\) is future timelike, \(\dot R > \lvert\dot c\rvert\);
the curvature (4) is positive. They imply that distinct positions are
nested and never meet.}

\emph{Proof.} With
\(S = R^{-1}\big(c, \tfrac12(1 - \lvert c\rvert^2 + R^2), \tfrac12(1 + \lvert c\rvert^2 - R^2)\big)\)
the first two statements are algebra. The leaf's metric is
\(h = R^2g_0\), so Lemma 1 gives \(h/N^2\) the curvature
\((\dot R^2 - \lvert\dot c\rvert^2)/R^2\). The equivalences are Lemma 1,
part 3, with \(A = \dot R\) and \(b = -\dot c\). For \(s < t\),
\(\lvert c(t) - c(s)\rvert \le \int_s^t\lvert\dot c\rvert < \int_s^t\dot R = R(t) - R(s)\),
so the position at \(t\) contains the one at \(s\) and does not meet it.
\(\square\)

The converse fails without the forced advance. Take \(R = 1 + t\) and
\(c = (\cos t, \sin t, 0, 0)\): for \(s < t\),
\(\lvert c(t) - c(s)\rvert = 2\lvert\sin\tfrac{t-s}2\rvert < t - s\), so
all distinct positions are nested, yet \(\dot R = \lvert\dot c\rvert\)
and the curve is null at every instant. The point of each position that
the centre moves away from stands still for that instant: there
\(N = \dot R - \lvert\dot c\rvert = 0\). Theorem 3.1 of the derivation,
the forced advance by its seven routes, makes every point of a KS leaf
advance, so no KS history is of this kind.

In KS the advance is outward at every point, by the derivation's Theorem
3.1 and because the leaf's own proper time increases there {[}W4{]}. So
the leaf's history is a future timelike curve: the centre can never move
as fast as the radius grows. On the light cone one point of the leaf
stands still for an instant. Outside it part of the leaf moves inward,
and neighbouring positions cross.

For two positions at a finite distance,
\(\langle S_1, S_2\rangle = (R_1^2 + R_2^2 - \lvert c_1 - c_2\rvert^2)/2R_1R_2\),
and one contains the other exactly when this exceeds \(1\). Then it is
\(\cosh\Delta\), where \(\Delta\) is the advance between them.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{a-star-is-a-velocity-in-the-same-space}{%
\subsection{4. A star is a velocity in the same
space}\label{a-star-is-a-velocity-in-the-same-space}}

Schwarzschild's star of uniform density has a round leaf: a cap of a
three-sphere of radius \(a\), with \(a^2 = 3/8\pi G\rho\) and \(c = 1\).
Its clock rate at each point is a function \(N\) on that cap.

\textbf{Theorem 2.} \emph{Let a static metric \(-N^2dt^2 + a^2g_0\) on a
region of the round \(S^3\) have a stress tensor with isotropic
pressure. Then \(N = A - b\cdot x\). At every point}
\[(\rho + p)\,N = \frac{A}{4\pi Ga^2}, \qquad (\rho + 3p)\,N = \frac{3\,b\cdot x}{4\pi Ga^2}, \qquad \frac{\rho + 3p}{3(\rho + p)} = \frac{b\cdot x}{A}. \tag{5}\]
\emph{Light in the star travels on a space of constant curvature
\((A^2 - \lvert b\rvert^2)/a^2\), which is (4). If \(\rho + 3p > 0\), so
that the lapse is least at the centre, a star that includes its centre
has \(N > 0\) throughout exactly when \((A, b)\) is timelike.}

\emph{Proof.} The spatial Einstein equations are
\(N\,\mathrm{Ric}_{ij} - \nabla_i\nabla_jN = 4\pi G(\rho - p)Nh_{ij}\).
On the round leaf \(\mathrm{Ric} \propto h\), so \(\mathring LN = 0\)
and Lemma 1 applies. The constraint \(6/a^2 = 16\pi G\rho\) makes the
density uniform. The remaining equation is
\(\Delta N = 4\pi G(\rho + 3p)N\), and
\(\Delta(b\cdot x) = -3\,b\cdot x/a^2\). This gives the second relation
in (5), and \(\rho = 3/8\pi Ga^2\) gives the first. For
\(\rho + 3p > 0\) the shift \(b\) points to the centre, where
\(b\cdot x = \lvert b\rvert\) and \(N\) is least, so \(N > 0\) on the
star exactly when \(A - \lvert b\rvert > 0\). Without that hypothesis
positivity on a cap says less: \(N = x_4\) is positive on a small cap
round the north pole with \(A = 0\). \(\square\)

So the function that says how fast each point of a growing leaf advances
is also the function that says how fast each clock in a star runs. The
growth \(A\) is carried by \(\rho + p\), the density that resists
acceleration. The shift \(b\) is carried by \(\rho + 3p\), the density
that attracts. Without gravitating density there is no shift.

\textbf{Corollary 1.} \emph{Let \(w = p/\rho\) at the centre and
\(\beta = \lvert b\rvert/A\), the star's speed in the space of leaves.
Then}
\[\beta = \frac{1 + 3w}{3(1 + w)}, \qquad \frac{2GM}{R} = 1 - \frac1{9\beta^2}. \tag{6}\]

\emph{Proof.} The first is (5) at the centre. At the surface \(p = 0\),
so (5) gives \(\lvert b\rvert\cos\chi_R = A/3\), and
\(2GM/R = \sin^2\chi_R\). \(\square\)

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
at the centre
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(w\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\beta\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(2GM/R\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Einstein's static universe, no shift & \(-\tfrac13\) & \(0\) & (no
surface) \\
weightless limit & \(0\) & \(\tfrac13\) & \(0\) \\
radiation & \(\tfrac13\) & \(\tfrac12\) & \(\tfrac59\) \\
stiffest causal matter, \(p = \rho\) & \(1\) & \(\tfrac23\) &
\(\tfrac34\) \\
\textbf{Buchdahl's bound} & \(\infty\) & \(\mathbf 1\) &
\(\mathbf{\tfrac89}\) \\
\end{longtable}

At \(\beta = 1\) the centre's clock stops and light in the star travels
as in flat space. Beyond it the clock rate would vanish on a sphere
inside the matter, and no static star exists. De Sitter space is the far
end: \(A = 0\), all shift and no growth, \(\rho + p = 0\). In KS matter
obeys \(p \le \rho\), because its sound speed is within the four-speed
budget ({[}Archive{]}, §76.1), so its uniform stars stop at
\(\beta = \tfrac23\) and never reach the cone. The compactness
\(\tfrac34\) for \(p \le \rho\) is a known number. What is added is its
place in the ladder.

The centre of any static star of perfect fluid is round to second order,
so the first relation in (6) holds at the centre of every such star,
with \(\beta\) read from the clock rate and its Laplacian there.

\textbf{Remark 1 (the star and the universe).} For a closed Friedmann
universe with scale factor \(a\) and \(H = \dot a/a\), the field
equations give
\[\frac{\ddot a/a}{\dot H - 1/a^2} = \frac{\rho + 3p}{3(\rho + p)},\]
the ratio in (5). For constant \(w\), while curvature is negligible,
\(a \propto t^{1-\beta}\): dust gives \(t^{2/3}\), radiation
\(t^{1/2}\), stiff matter \(t^{1/3}\). So one number of the matter fixes
both how fast a universe full of it decelerates and how close a star
with it at the centre stands to Buchdahl's cone. The reason is that both
are the ratio of the attracting density to the resisting one.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{shells-that-do-not-cross}{%
\subsection{5. Shells that do not
cross}\label{shells-that-do-not-cross}}

In a quasi-spherical Szekeres universe matter lies on round two-spheres
that are not concentric. The distance from the shell \(r\) to the next,
in the direction \(\hat n\), is \(H = \Phi' + \Phi\,\vec W\cdot\hat n\),
with \(\Phi\) the shell's radius and \(\vec W\) the drift of its dipole
{[}R1{]}. This is Lemma 1 on \(S^2\), with \(A = \Phi'\) and
\(b = -\Phi\vec W\). So neighbouring shells do not meet exactly when
\((\Phi', \Phi\vec W)\) is timelike, which is Hellaby and Krasiński's
condition in the form given in {[}R1{]}. What Lemma 1 adds is its
length: \(\Phi'^2 - \Phi^2\lvert\vec W\rvert^2\) is the curvature of the
shell's unit sphere rescaled by \(1/H^2\). It is the two-sphere's
version of (4).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-translations-of-null-infinity}{%
\subsection{6. The translations of null
infinity}\label{the-translations-of-null-infinity}}

Far from an isolated mass, light rays reach null infinity in a direction
\(\hat n\) at a retarded time \(u\). A supertranslation shifts that time
by any function \(f(\hat n)\) (Bondi, van der Burg and Metzner 1962;
Sachs 1962). It changes the shear of a cut of null infinity by
\(\mathring Lf\), up to normalisation.

\textbf{Theorem 3.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{The supertranslations without shear are
  \(f = t - \vec x\cdot\hat n\): the spacetime translations. The light
  cone of the point \((t, \vec x)\) meets null infinity at \(u = f\).
  The curvature of the sphere rescaled by \(f\) is the interval
  \(t^2 - \lvert\vec x\rvert^2\), and the cut is later in every
  direction exactly when \((t, \vec x)\) is future timelike.}
\item
  \emph{Let \(F\) be a function on the round leaf and \(S^2\) a shell at
  polar angle \(\chi\). The trace-free part of \(\nabla\nabla F\) along
  the shell is the shell's own \(\mathring L\) of \(F\) restricted to
  it. So a placement of the leaf, \(A - b\cdot x\), restricts to a
  translation on every shell,}
  \[\big(A - b_4\cos\chi,\;\; \sin\chi\,\vec b\,\big), \tag{7}\]
  \emph{with a timelike placement restricting to a timelike
  translation.}
\end{enumerate}

\emph{Proof.} Part 1 is Lemma 1 on \(S^2\), and
\(r = \lvert\vec x + s\hat n\rvert = s + \vec x\cdot\hat n + O(1/s)\)
gives \(u = t - \vec x\cdot\hat n\) along the ray from the point. For
part 2, the Hessian of \(F\) along the shell is the shell's Hessian plus
the normal derivative of \(F\) times the shell's second fundamental
form, which is a multiple of its metric. The restriction (7) is
substitution, and it stays positive because \(A - b\cdot x\) is.
\(\square\)

In general relativity the four translations are the special
supertranslations that leave no memory. Here they are placements. Moving
or growing the whole leaf looks like a translation from every shell. A
change of the leaf's \emph{shape} has harmonics \(m \ge 3\), and its
part with \(\ell \ge 2\) on a shell is a supertranslation with shear,
the kind that gravitational memory leaves behind. The split between
gauge and memory at null infinity is the split between where the leaf is
and what shape it has.

\textbf{How large the mark is.} When two masses circle each other and
merge, and give out the energy \(\Delta E\) in waves, the strain that
stays behind at the distance \(r\) is
\[\Delta h_+ = \frac{G\,\Delta E}{24\,r}\,\sin^2\iota\,(17 + \cos^2\iota),\]
with \(\iota\) the angle at which the orbit is seen (Christodoulou 1991;
Wiseman and Will 1991). It comes from one balance on the shell, whose
left side is (2) with \(n = 2\) and which counts the energy carried off
by matter and by waves alike (test 3026). On a closed leaf there is one
difference. A gravitational wave cannot be longer than the leaf, and its
frequency is at least \(\sqrt6/a\). In an infinite space the number of
very long waves that go with the lasting shift is infinite. Here it is
finite.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{what-places-the-leaf}{%
\subsection{7. What places the leaf}\label{what-places-the-leaf}}

\textbf{A leaf with no matter.} The conformal maps of the leaf act on
its placements as the Lorentz group \(SO^+(1,4)\), which is also de
Sitter's symmetry group. It carries any timelike \((A, b)\) to any other
of the same length. So an empty leaf has no preferred rest frame, and
that is de Sitter invariance. The possible rest frames form the
hyperbolic space \(H^4\) of unit timelike vectors.

\textbf{A leaf with matter.} The leaf is the matter's rest frame, by the
postulate, so matter picks the rest frame and nothing is added by hand.
On a smooth leaf four conditions, each stated without mentioning matter,
single out the same history, \(\dot c = 0\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  least slip:
  \(\int\lvert\partial_\tau X\rvert^2dV = 2\pi^2R^3(\dot R^2 + \lvert\dot c\rvert^2)\)
  is least;
\item
  most advance: \(\Delta\) between two positions of given radii, and
  \(\int\sqrt{\dot R^2 - \lvert\dot c\rvert^2}\,d\tau/R\) along a
  history, are greatest;
\item
  least shared information: the field on \(E^4\) that induces gravity is
  conformally invariant, so what two positions share depends on
  \(\Delta\) alone, \(I = -\tfrac12\sum_nn^2\ln(1 - e^{-2n\Delta})\),
  and falls as \(\Delta\) grows {[}S2{]};
\item
  greatest joint entropy, since each position's own entropy does not
  depend on its placement.
\end{enumerate}

The first measures displacement in \(E^4\), the second is geometry in
\(dS_5\), and the last two are statistical. They agree because each
depends on the shift only through its length, and each is best when that
length is zero. The last three depend on it through the light cone
alone. The closed Friedmann universe is this concentric history.

\textbf{What placement leaves over.} Split the motion of matter along
the leaf into the harmonics of the sphere. There is no part without a
direction: that part of the motion is growth. A part with \(\ell = 1\)
that is a gradient is the shift of the centre, and placement takes it
away. A part with \(\ell = 1\) that is a rotation cannot be there. A
flow that rotates has no surfaces at right angles to it, so its matter
would lie on no leaf {[}W4{]}. What is left has \(\ell \ge 2\), and it
is made by lumps.

\textbf{Remark 2 (information about the rest frame).} The volume of the
rescaled leaf, as a probability density on the unit sphere, is
\(K^{3/2}/2\pi^2N^3\): Poisson's kernel for the point \((A, b)/\sqrt K\)
of \(H^4\). Its Fisher information about the rest frame is \(\tfrac94\)
of the hyperbolic metric. It is the same number as the leaf's tension in
Planck units, \(\sigma = \tfrac94\) {[}W1{]}, and the archive derives
the two together ({[}Archive{]}, §71). On the sky, an \(S^2\), the same
construction is the aberration of a uniform scatter of sources seen by a
moving observer, and the factor is \(\tfrac43\) per source.

\textbf{Lumps.} A mass \(M\) tilts the leaf. At distance \(r\) outside
it the angle is \(\alpha\), with \(\sin\alpha = \sqrt{2GM/r}\), and
matter held there moves at that angle to the leaf's normal. So with
matter in lumps the rest frame is not the same at every point. For dust
around one mass, the case computed, moving the leaf's positions rigidly
changes the acceleration each shell needs by a two-parameter family, and
the part outside that family is not zero. It is the same for every
placement, and its share of the whole grows nearly in proportion to
\(GM/R_0\), with a coefficient that depends on the shells sampled (test
177). Outside a static mass, least slip is Hamilton's principle: the
leaf's slope \(\nabla w\) gives
\(d\tau/dt = 1 - \tfrac12(v^2 + \lvert\nabla w\rvert^2)\), so the
greatest proper time makes \(\int(\tfrac12v^2 - \Phi)\,dt\) stationary
with \(\Phi = -\tfrac12\lvert\nabla w\rvert^2 = -GM/r\) (test 302;
{[}W4{]}). Inside matter \(\Phi\) is \(\ln N\) {[}R2{]}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{8. Summary}\label{summary}}

In all four the squared length is the curvature of the sphere rescaled
by its own advance. The universe expands without crossing its past for
the same reason that a star does not collapse: growth beats shift.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(A\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(b\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
timelike
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
null
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
spacelike
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{the leaf's history} & \(\dot R\) & \(-\dot c\) & every point
advances; positions nested & one point stands still & part moves inward;
positions cross \\
\textbf{Szekeres shells} & \(\Phi'\) & \(-\Phi\vec W\) & no crossing &
first contact & crossing \\
\textbf{a uniform star} & \(\propto \rho + p\) & \(\propto \rho + 3p\) &
a static star & Buchdahl's bound & no static star \\
\textbf{null infinity} & \(t\) & \(\vec x\) & later for everyone & along
a light ray & earlier for some \\
\end{longtable}

\textbf{Limits.} The star is exact for uniform density and holds at the
centre for any perfect fluid. The leaf's history is the homogeneous one.
A non-round leaf has shape modes, and (2) measures how far they are from
a placement.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification}{%
\subsection{Appendix V. Verification}\label{appendix-v.-verification}}

Every script runs alone under \texttt{python3\ -I};
\texttt{RUN\_LOG.txt} is the output of the final run.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
checks
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Lemma 1 and (2) & \texttt{p14\_checks} P1, P2, P3; test 3026 P1 to P3
for \(S^2\) and \(S^3\) \\
Theorem 1 and the finite statement; nesting from the advance, and the
null history that nests & \texttt{p14\_checks} P5, P6, C1; test 632 P4,
P5; test 3080 P1, P3; test 756 P1--P3 \\
Theorem 2, and its hypothesis \(\rho + 3p > 0\) & \texttt{p14\_checks}
P7, C2; test 318 P3 to P6; test 756 P4, C1 \\
Corollary 1 and the table & \texttt{p14\_checks} P8, C4 \\
Remark 1 & \texttt{p14\_checks} P9 \\
Section 5 & test 632 P1 to P3; \texttt{p14\_checks} P1 \\
Theorem 3 & \texttt{p14\_checks} P4, P10, C3 \\
the four conditions in Section 7 & \texttt{p14\_checks} P6; test 3080
P1, P4 \\
Remark 2 & \texttt{p14\_checks} P11 \\
the size of memory, and the longest wave & test 3026 P5, P6, P8 \\
lumps, and Hamilton's principle & test 177 P1 to P4; test 302 P5 \\
\end{longtable}

\textbf{Use of AI systems.} The programme is the author's. Google's
Gemini wrote the first draft of this paper and tests 3026 and 3080.
Anthropic's Claude wrote the other scripts, test 756 among them. Claude
checked the draft against its sources and scripts and against the
deposited papers, found that its results share one light cone, added
Lemma 1's common form, the shift law in Theorem 2, Corollary 1, Remark 1
and Theorem 3's second part, and rewrote the text. Every claim is
checked by a script here or in a cited bundle, or is a cited result. All
errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  M. A. Abramowicz, N. Andersson, M. Bruni, P. Ghosh and S. Sonego,
  \emph{Gravitational waves from ultracompact stars: the optical
  geometry view of trapped modes}, Class. Quantum Grav. 14 (1997)
  L189--L194.
\item
  T. N. Bailey, M. G. Eastwood and A. R. Gover, \emph{Thomas's structure
  bundle for conformal, projective and related structures}, Rocky
  Mountain J. Math. 24 (1994) 1191--1217.
\item
  H. Bondi, M. G. J. van der Burg and A. W. K. Metzner,
  \emph{Gravitational waves in general relativity. VII. Waves from
  axi-symmetric isolated systems}, Proc. R. Soc. Lond. A 269 (1962)
  21--52.
\item
  H. A. Buchdahl, \emph{General relativistic fluid spheres}, Phys.
  Rev.~116 (1959) 1027--1034.
\item
  J. de Boer, F. M. Haehl, M. P. Heller and R. C. Myers,
  \emph{Entanglement, holography and causal diamonds}, J. High Energy
  Phys. 08 (2016) 162.
\item
  D. Christodoulou, \emph{Nonlinear nature of gravitation and
  gravitational-wave experiments}, Phys. Rev.~Lett. 67 (1991)
  1486--1489.
\item
  J. Frauendiener, \emph{A note on the conformal geometry of the
  2-sphere}, arXiv:2607.14133 (2026).
\item
  R. Geroch, \emph{Asymptotic structure of space-time}, in
  \emph{Asymptotic Structure of Space-Time}, eds.~F. P. Esposito and L.
  Witten (Plenum, 1977).
\item
  C. Hellaby and A. Krasiński, \emph{You cannot get through Szekeres
  wormholes: regularity, topology and causality in quasispherical
  Szekeres models}, Phys. Rev.~D 66 (2002) 084011.
\item
  U. Hertrich-Jeromin, \emph{Introduction to Möbius Differential
  Geometry} (Cambridge University Press, 2003).
\item
  M. Obata, \emph{Certain conditions for a Riemannian manifold to be
  isometric with a sphere}, J. Math. Soc. Japan 14 (1962) 333--340.
\item
  R. K. Sachs, \emph{Gravitational waves in general relativity. VIII.
  Waves in asymptotically flat space-time}, Proc. R. Soc. Lond. A 270
  (1962) 103--126.
\item
  A. G. Wiseman and C. M. Will, \emph{Christodoulou's nonlinear
  gravitational-wave memory: evaluation in the quadrupole
  approximation}, Phys. Rev.~D 44 (1991) R2945--R2949.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}Archive{]} \emph{Kinematic Selection research archive}: the
  derivation and its test suite. Concept DOI
  \href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.
\item
  {[}R1{]} \emph{Szekeres's dipole function is a Doppler factor: the
  shells of a quasi-spherical Szekeres slice as observers in velocity
  space}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322815}{10.5281/zenodo.24322815}.
\item
  {[}R2{]} \emph{Clocks inside a star: the tilt of the Flamm embedding
  times the focusing of radial light}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322811}{10.5281/zenodo.24322811}.
\item
  {[}S2{]} \emph{What two round spheres share: the free field of flat
  four-space gives half a thermal partition function, whose three terms
  are Stefan--Boltzmann, the entropy of one sphere and the Casimir
  energy}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322823}{10.5281/zenodo.24322823}.
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\item
  {[}W5{]} \emph{A closed universe with a tension: what a flat
  four-space base excludes in cosmology, and where the data stand in
  November 2026}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322835}{10.5281/zenodo.24322835}.
\end{itemize}

\end{document}